\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks,bookmarks=false]{hyperref}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathbb F}
\date{29 December 2026}
\author{Pengcheng Chen}
\title{Small norms and unit bases in split orders over a valued domain}
\begin{document}
\maketitle
\begin{abstract}
Consider a monogenic order defined by a product of distinct monic
linear factors plus a unit. Assume that a real-valued nonarchimedean
valuation is nonpositive on the nonzero elements of the coefficient
domain and negative on at least one difference of centers.
Outside scalar multiples of units, the degree of the norm is at
least the minimum weighted degree of a center, with edge weights
given by the degrees of the pairwise differences. We determine when this
bound is attained, classify the equality orbits and count them when
the ring of elements of degree at most zero is finite. Linear
representatives suffice except in a specific four-center configuration,
where quadratic representatives are also needed.
The proof makes every branch degree nonnegative by multiplication
by natural units. It also gives a unit basis over the coefficient
domain without assuming discreteness, normality or a restriction on
the characteristic.
\end{abstract}

\section{A valuation criterion}

For a monic polynomial obtained by adding a unit to a product of
linear factors, those factors become units in the quotient.
Multiplying by them preserves the degree of the norm. How small
can that degree be outside scalar multiples of units? Over
$\F_2[T]$ with centers $0,1,T$ the natural cut bound is one, yet
the first such degree is two. With centers $0,1,T,T+1$ the bound
is two and there are exactly two equality orbits, both quadratic.

Theorem~\ref{norm} gives the bound. Theorem~\ref{sharp} determines
attainment and the possible shapes. Proposition~\ref{orbits} and
Corollary~\ref{counts} identify repetitions and count orbits.
The argument takes place in the polynomial order. Its normalization
can have extra units, even for a plane cubic as in the final example.

Let $A$ be a domain with fraction field $K$,
equipped with a real-valued nonarchimedean valuation $\nu$ on $K$.
Write $\delta=-\nu$, put $\delta(0)=-\infty$ and assume
$\delta(x)\ge0$ for $x\in A\setminus\{0\}$. We call $\delta$ the
degree. Thus the degree of a sum is at most the larger degree,
with equality for unequal degrees.
In particular all units have degree zero. Take distinct $x_i\in A$,
$1\le i\le d$, $d\ge2$, and $a\in A^\times$. Suppose
$\delta(x_i-x_j)>0$ for at least one pair. Set
\[
 f(Z)=\prod_i(Z-x_i)+a,\qquad R=A[Z]/(f),\quad
 \beta=Z\bmod f,\quad u_i=\beta-x_i.
\]
\begin{theorem}\label{unit}
The polynomial $f$ is separable and irreducible over $K$ and splits
over its completion at $\nu$. For any index $h$, multiplication gives an isomorphism
\[
 A^\times\times\Z^{d-1}\longrightarrow R^\times,\qquad
 (c,(n_i)_{i\ne h})\longmapsto c\prod_{i\ne h}(\beta-x_i)^{n_i}.
\]
\end{theorem}
\paragraph{Previous work.}
For shift one and complex polynomial centers, see
\cite[Lemmas 2.1--2.2 and Proposition 2.3]{Chen} for the root
estimates, irreducibility, cut argument and unit basis. For the
strict cubic case see also \cite[Proposition 4]{Zi}.
We use the interpolation and exchange method of \cite{Chen}.
In the strict degree setting with centers $0,p_1,\ldots,p_{d-1}$
of increasing positive degrees after the initial zero, the cut
bound below equals $\sum_i\deg p_i$. The same number occurs in
Ziegler's height bound for nonconstant units
\cite[\S3, Proposition 3]{Zi2}. Height counts positive contributions.
The degree of the norm uses the signed sum, which vanishes on units.
For general nonzero elements we first make every contribution
nonnegative by integral translations and then analyze equality in
the cut bound.

In the quadratic case over $k[T]$ in characteristic different from
two, completing the square gives $D=z^2-a$ with
$z=(x_1-x_2)/2$. The threshold is $\deg D/2$, familiar from
the continued fraction criterion in \cite[Proposition 3.9]{Mer}.
For a number field analogue of a small norm problem up to associates,
see \cite[Theorem 1]{LP} on simplest cubic fields.
The graph calculations take
place over the reals regardless of the characteristic of $K$.
We compare earlier results on graph reduction below, and discuss
the affine hyperplane question of Ford \cite[Example 1.5]{Ford}
in the last section.

\begin{proof}[Proof of splitting and irreducibility]
Write $w_{ij}=\delta(x_i-x_j)$ for distinct indices, $w_{ii}=0$,
$s_i=\sum_j w_{ij}$, $D_i=\prod_{j\ne i}(x_i-x_j)$.
The relation of degree-zero differences together with equality
is an equivalence relation by nonnegativity and the ultrametric
inequality. The positive edges connect different classes, so
$s_i>0$ and the graph is connected. In the completion at $\nu$,
\[
 f(x_i+z/D_i)=a+z\prod_{j\ne i}\left(1+\frac{z}{D_i(x_i-x_j)}\right).
\]
The correction coefficients in the factors have strictly positive
valuation. The reduction is $\bar a+z$, giving a unit root by
simple-root lifting. Explicitly, starting at $-a$, Newton correction
preserves the unit derivative and at least doubles the positive
valuation of a nonzero error, so convergence holds also for real
value groups. Thus roots $\beta_i$ satisfy
$\delta(\beta_i-x_i)=-s_i$ and for $i\ne j$,
$\delta(\beta_i-x_j)=\delta(\beta_i-\beta_j)=w_{ij}$.
They are distinct. Thus each root defines a different branch.

The degree is nonnegative even on every nonzero element
of the integral closure $\widetilde A$ of $A$ in $K$. Indeed for
$x\in\widetilde A\setminus\{0\}$, a common nonzero denominator
$b\in A$ for a finite set of $A$-module generators of $A[x]$
gives $b x^n\in A$ for every $n\ge0$. Thus
$\delta(b)+n\delta(x)\ge0$ for all $n$, forcing $\delta(x)\ge0$.
In a proper monic factorization over $K$ the coefficients are
integral over $A$ as symmetric functions of integral roots. They
therefore belong to $\widetilde A$, on whose units the degree
vanishes. Choose a positive
edge $ij$ across the partition of roots, with $i$ in the root
set $I$ of the first factor $g$ and $j$ outside $I$. Then
$\delta(g(x_j))=\sum_{l\in I}w_{jl}\ge w_{ji}>0$. This contradicts
$g(x_j)\mid a$ in $\widetilde A$. In particular $R$ embeds in
$K(\beta)$ and is a domain.

\end{proof}

\section{Reducing the vector of degrees}\label{reduction}
For a nonempty proper subset $I$ of the vertex set put
\[
 C(I)=\sum_{i\in I,\,j\notin I}w_{ij},\qquad
 \kappa=\min_I C(I),\qquad w(i,J)=\sum_{j\in J}w_{ij}.
\]
Call a vector effective if all its coordinates are nonnegative.
Let $L$ have diagonal $s_i$ and off-diagonal entries $-w_{ij}$.
Its kernel consists of constants by the identity
$z^tLz=\sum_{i<j}w_{ij}(z_i-z_j)^2$ and connectivity.
For $0\ne u\in R$ write $v_i$ for the degree of its evaluation
at $\beta_i$. Then
\[
 N(u):=\delta(\operatorname{Norm}_{K(\beta)/K}u)=\sum_i v_i\ge0
\]
since multiplication on the power basis has determinant in $A$.
Write $U=\langle u_1,\ldots,u_d\rangle$. The $u_i$ are units because
$\prod_i u_i=-a$. Their degree vectors are the columns of $-L$.
For $n\in\Z^d$, multiplication by $\prod_i u_i^{n_i}$ replaces $v$
by $v-Ln$ and preserves $N(u)$. We call this a translation.
Below, the polynomial representative of a translate always means
its unique representative in $A[Z]$ of degree less than $d$.

For divisor equivalence on graphs see \cite{BN}.
Integer combinations of Laplacian columns for real weights already
occur in \cite[\S1]{JM}, where the inequality defining a linear
system is coordinatewise $>-1$. For reduced representatives and
an ordering argument see \cite[Theorem 3.5 and proof of Lemma 4.1]{JM2}.
One can also adjust the threshold in that ordering argument.
If no translate of $v$ is effective, the translates with every entry
$>-1$ form a finite set by the boundedness argument below. Thus
some $0<\eta<1$ makes every translate have an entry $\le-\eta$.
Applying the reduced-divisor ordering of \cite{JM2} to
$v-(1-\eta)\mathbf1$ with empty linear system, then shifting
back, gives a translate whose entries are strictly below the weight
to earlier vertices in that ordering. We give a direct minimization
proof. The key extra step is to exclude this ordering for elements
of the order by interpolation.

\begin{lemma}\label{effective}
Every nonzero element of $R$ has a translate with effective degree
vector.
\end{lemma}
\begin{proof}
Minimize $\sum_i\max(-v_i,0)$ over the translates. The sum of
coordinates is fixed, so a bound on the objective bounds every
coordinate. A bounded set meets the lattice of translations in
finitely many points. Indeed, after pinning one integer exponent
at zero, the remaining columns of $L$ are linearly independent
over $\mathbb R$. The inverse linear map on the sum-zero space
takes bounded sets to bounded sets.

If a minimizing vector has $v_q<0$, fix this index $q$. Among
minimizers with $v_q<0$ minimize $\sigma^tv$, where
$L\sigma$ equals one off $q$ and $1-d$ at $q$. Such a $\sigma$
exists since the right side has sum zero. Starting with $J=\{q\}$,
adjoin any vertex $i$ outside $J$ satisfying $v_i<w(i,J)$.
If this stops with nonempty complement $I$, replace $v$ by
$v-L\mathbf1_I$. Coordinates in $I$ remain nonnegative and those
in $J$ can only increase. Either the negative mass decreases
or every negative coordinate, including $v_q$, stays unchanged.
$\sigma^tv$ decreases by $|I|$, again impossible.
Thus the procedure orders all vertices. The initial strict inequality
at $q$ holds since $w_{qq}=0$. Each inequality, once true, persists
because the weights are nonnegative. Every nonempty initial set
$J$ therefore satisfies $v_i<w(i,J)$ for all $i\in J$.

Take the polynomial representative $H(\beta)$ of the translated
element, with $r=\deg H<d$. On the first $r+1$ vertices we have
\[
 [Z^r]H=\sum_{i\in J}\frac{H(\beta_i)}
                 {\prod_{j\in J\setminus\{i\}}(\beta_i-\beta_j)} .
\]
Every term has negative degree, contrary to the sign condition on
$A$. This includes $r=0$.
\end{proof}

\begin{theorem}\label{norm}
If $0\ne u\in R$ and $N(u)<\kappa$, then
$u=c\prod_{i\ne h}u_i^{n_i}$ with $0\ne c\in A$ and $n_i\in\Z$,
uniquely for each omitted index $h$.
If $N(u)=\kappa$ and there is no such expression, some translate
has degree vector
\begin{equation}\label{boundary}
 v_i=0\quad(i\in B),\qquad v_i=w(i,B)\quad(i\notin B),
 \qquad C(B)=\kappa .
\end{equation}
In the latter case, every translate with effective vector and
polynomial representative of degree $r$ in $Z$ satisfies
\eqref{boundary} for some $B$ of size $r$.
\end{theorem}
\begin{proof}
Use Lemma~\ref{effective}. If the translated representative is
constant the assertion follows, using $\prod_i u_i=-a$.
Uniqueness follows by summing degrees to identify the scalar
degree, then using $\ker L$ and the pinned coordinate to identify
all exponents. Cancellation in the domain $R$ gives the scalar itself.
Otherwise let $r=\deg H\ge1$. Following the exchange argument in
\cite[Lemma 2.2]{Chen}, choose a set $J$ of $r+1$ vertices maximizing
\[
 \sum_{\substack{i<j\\i,j\in J}}w_{ij}-\sum_{i\in J}v_i.
\]
Interpolation as in Lemma~\ref{effective} gives some $i\in J$
with $v_i\ge w(i,J)$, since the leading coefficient is nonzero.
Put $B=J\setminus\{i\}$. Replacing $i$ by any $k\notin B$ gives
\[
 w(k,B)-v_k\le w(i,B)-v_i\le0 .
\]
By nonnegativity,
$N(u)\ge\sum_{k\notin B}v_k\ge C(B)\ge\kappa$.
Equality forces every omitted coordinate on $B$ to vanish and
each coordinate off $B$ to equal its cross weight. This proves
\eqref{boundary} with $|B|=r$.
\end{proof}

\begin{proof}[Completion of the unit theorem]
If $u$ is a unit then $N(u)=0<\kappa$. The scalar in
Theorem~\ref{norm} is a unit since its $d$th power is a unit.
Conversely the indicated products are units. This proves
Theorem~\ref{unit}. In particular $R^\times=A^\times U$.
\end{proof}

\section{Attainment of the cut bound}

The weights here are more special than general graph weights.
Put $D=\max w_{ij}>0$. The relation $w_{ij}<D$ partitions the
vertices into diameter classes, by the ultrametric inequality.

\begin{lemma}\label{cuts}
We have $\kappa=\min_i s_i$. A minimum cut with at least two
vertices on both sides can occur only for $d=4$ with two disjoint
pairs of weight zero and all other edges of weight $D$.
Such a cut separates both zero pairs.
\end{lemma}
\begin{proof}
For a cut with sides $B,I$ each of size at least two, suppose
first that $B$ lies in a single class. Every vertex of $B$ sees
an edge of weight $D$ across the cut. For $i\in B$ this gives
$C(B)\ge w(i,I)+(|B|-1)D>s_i$. The same applies to $I$.
In the remaining case each vertex still sees a cross edge of
weight $D$, and the same estimate now gives $C(B)\ge s_i$
for every vertex. This proves the minimum formula. Equality at
a minimum forces all within-side weights to be $D$, and every
vertex to see exactly one cross edge of weight $D$ with all its
other cross weights zero. A vertex cannot have two zero neighbors
in the opposite side since these would be at distance zero from
one another. Each side thus has exactly two vertices and the two
zero edges form a matching across the cut. Conversely, in this
graph the cut with a positive edge on each side has weight
$2D=\min_i s_i$.
\end{proof}
Put $A_0=\{c\in A:\delta(c)\le0\}$. The degree inequalities make
$A_0$ a subring whose nonzero elements have degree zero. Write
$E_i=\{j:w_{ij}=0\}$, including $i$. A zero class lies in a diameter class
but may be strictly smaller. Vertices in a single zero class have identical
weight rows, by the ultrametric inequality. A scalar multiple of a
unit has norm degree $\kappa$ precisely when its nonzero scalar
$c\in A$ satisfies $d\delta(c)=\kappa$.

\begin{theorem}\label{sharp}
For the elements of norm degree $\kappa$ outside
$(A\setminus\{0\})U$, a complete list of representatives modulo
$U$, allowing repetitions, is as follows. In both cases
$b,c\in A_0\setminus\{0\}$.
\begin{enumerate}
\item $c+b(\beta-x_i)$, with $s_i=\kappa$ and
$\delta(c+b(x_j-x_i))=0$ whenever $j\ne i$ and $w_{ij}=0$.
\item In the exceptional four-vertex case of Lemma~\ref{cuts},
$c+b(\beta-x_k)(\beta-x_l)$ with $w_{kl}=D$.
\end{enumerate}
The linear shape occurs at a prescribed minimum vertex $i$ exactly
when $|E_i|<|A_0|$. The quadratic shape always occurs in the
exceptional configuration. Thus the lower bound is attained outside
the scalar multiples of units exactly when one of these alternatives
holds.
\end{theorem}
\begin{proof}
Take \eqref{boundary}. Multiplication by $\prod_{i\notin B}u_i$
subtracts $L\mathbf1_{B^c}$. The resulting coordinates are zero on
$B^c$ and $w(i,B^c)$ on $B$, interchanging the two sides. After any such translation take
the new representative $H$ of degree $r<d$ in the power basis. Its degree need not be the old degree.

If one side is a singleton we may now assume $B=\{i\}$. For $d\ge3$
the other vertices cannot all lie in one diameter class, since
then $s_i=(d-1)D$ and each other $s_j$ would be smaller.
Choose $j$ outside the class of $i$, then $k\ne i$ outside
the class of $j$. Thus $w_{ij}=w_{jk}=D$.
On $\{i,j,k\}$ we have $v_t<w(t,\{i,j,k\})$ for all three
vertices. Any further vertex sees at least one positive edge to
$j,k$, so this strict inequality persists on adjoining it.
Interpolation rules out $r\ge2$. For $d=2$ this is automatic.
A nonzero scalar would have constant degree vector,
whereas \eqref{boundary} has a zero and a positive entry. Write
$H=c+b(Z-x_i)$. Subtracting the evaluations at $i$ and a vertex
joined to it by a positive edge gives $\delta(b)=0$.
Evaluation at $i$ gives $\delta(c)=0$. At a zero neighbor $j$,
the difference between $H(\beta_j)$ and $c+b(x_j-x_i)$ has
degree $-s_j<0$. Thus the latter must be nonzero, and this is
also sufficient for degree zero there.

Otherwise $B=\{k,l\}$ as in Lemma~\ref{cuts}. All $v_i<s_i$,
so interpolation on four points gives $r\le2$. Write
\[
 H=c+t(Z-x_k)+b(Z-x_k)(Z-x_l).
\]
On the triple consisting of $k,l$ and one other vertex, the
interpolation formula for the quadratic coefficient gives
$\delta(b)\le0$ if $b\ne0$, since the third vertex has degree $D$
and the two denominator weights there sum to $D$. The product
term has degree $-2D+D=-D$ at $k,l$ if present. Subtracting the
two evaluations now forces $t=0$, since a nonzero $t$ would
give degree at least $D$ for their linear difference.
Hence $b\ne0$ and both $b,c$ have degree zero.

Conversely, for the linear shape the positive edges give degree
$w_{ij}$, and the zero edges give degree zero by the noncancellation
condition. For the quadratic shape, the product has degree $-D$ on
the chosen edge and $D$ off it. Adding the constant gives
\eqref{boundary} in both cases. An effective vector of this form cannot
be equivalent to a positive constant vector $\lambda\mathbf1$.
Indeed if $v=\lambda\mathbf1+Lz$ with $z$ integral, then $z$
is nonconstant. On the nonempty proper set of its maximizers
the sum of $Lz$ is at least $\kappa$, contradicting
$\sum v_i=\kappa$ and nonnegativity. This excludes every scalar
multiple of a product of the units. For the linear shape we must
avoid $c/b=x_i-x_j$ for $j\in E_i\setminus\{i\}$. These are
$|E_i|-1$ distinct nonzero forbidden values in $A_0$. If $A_0$
is infinite take $b=1$ and choose $c$ outside this finite set and
zero. If it is finite it is a field, so every possible ratio lies
in it and every nonzero ratio is realized. This proves the criterion.
For the quadratic shape take $b=c=1$.
\end{proof}

\subsection{Identifications and orbit counts}
Write $P_B=\prod_{i\in B}u_i$.
\begin{proposition}\label{orbits}
The representatives in Theorem~\ref{sharp} are equivalent precisely
under the following operations and their compositions.
For the linear shape one can change the center within $E_i$ by
\[
 c+bu_i=c+b(x_j-x_i)+b u_j .
\]
For the two-point linear case or the four-point quadratic case
one can also use the complementary set via
\[
 (c+bP_B)P_{B^c}=-ab+cP_{B^c}.
\]
In addition one can scale both coefficients by any power of $-a$
modulo $U$, or by any element of $A^\times$ modulo $R^\times$.

No linear shape is equivalent to a quadratic one.
\end{proposition}
\begin{proof}
The displayed identities follow from $u_i-u_j=x_j-x_i$ and
$P_BP_{B^c}=-a$. Each indicated change is allowed for the specified
group. To see that these operations suffice, first suppose two equivalent representatives have
the same degree vector. The translating exponents are all equal by
$\ker L$, so $U\cap A^\times=\langle-a\rangle$. For equal vectors
of linear type the centers belong to the same zero class. For
quadratic type the zero coordinates specify $B$. After aligning
centers, comparison in the power basis gives exactly the stated
scaling, using $R^\times=A^\times U$ for the second equivalence.
If the vectors differ, write $v-v'=Lz$ and let $I$ be the set of
maximizers of the nonconstant integral vector $z$. Then
\[
 \kappa\ge\sum_{i\in I}v_i\ge\sum_{i\in I}(v_i-v'_i)
 \ge C(I)\ge\kappa .
\]
Indeed each edge across $I$ has an integral exponent jump at
least one. Equality gives $\operatorname{supp}v\subseteq I$ and
$\operatorname{supp}v'\subseteq I^c$. Thus $v$ and $v'$ have
disjoint supports. For two linear shapes
these are complements of zero classes, so there are just two such
classes. All cross weights equal $D$ by the ultrametric inequality.
Both centers are minimum vertices, so the classes have equal
size $n$. The set $I$ is a whole class, giving
$n^2D=C(I)=\kappa=nD$, hence $d=2$. Two quadratic shapes with
disjoint supports have complementary index sets. In each case
complementation aligns the degree vectors and the preceding scalar
argument applies. Finally in the
exceptional graph each zero pair $p,q$ satisfies
$(Lz)_p-(Lz)_q=2D(z_p-z_q)$. The difference within that pair is
zero for a linear shape and $\pm D$ for a quadratic one, so the
two shapes never coincide modulo units.
\end{proof}

\begin{corollary}[Finite degree-zero ring]\label{counts}
Suppose $|A_0|=q<\infty$. Count the elements in
Theorem~\ref{sharp} up to multiplication by $R^\times$.
For $d=2$ there are $q-1$ orbits. For $d\ge3$, let
$\mathcal E$ be the set of distinct zero classes $E_i$ with
$s_i=\kappa$, and let $\epsilon=1$ in the exceptional four-vertex
case and zero otherwise. The number of orbits is
\[
 \sum_{E\in\mathcal E}(q-|E|)+2\epsilon(q-1).
\]
For all $d\ge2$, the count modulo $U$ is obtained
by multiplying the corresponding answer by
$(q-1)/\operatorname{ord}_{A_0^\times}(-a)$.
\end{corollary}
\begin{proof}
Since $A_0$ is a finite domain, it is a field and
$A^\times=A_0^\times$. Fix a center in each minimum zero class
and normalize $b=1$. The linear constant term has $q-|E|$
choices, since the forbidden differences include zero when the
center itself is included. For $d=2$ both classes are singletons
and we use just one center by complementation. Returning to that
center by a second complementation only scales by $-a$.
For the exceptional graph the four choices of a positive edge
give two complementary pairs. Each pair contributes $q-1$
quadratic representatives after fixing one side and $b=1$.
Proposition~\ref{orbits} proves these counts have no further
identifications. Finally $R^\times/U\simeq
A_0^\times/\langle-a\rangle$, and multiplication on nonzero elements
is free since $R$ is a domain.
\end{proof}

\subsection{Examples and limits of the hypotheses}
\begin{example}
In $A=k[S]$ with centers $0,1,S,S+1$ the minimum cut has weight
two. The additional shape $1+\beta(\beta-S)$ has zero degrees
at the branches near $0,S$ and degree one at the other two.
It cannot be reduced to the first shape by unit multiplication.
Indeed the two positive coordinates of any vector of the first
shape are at the two vertices of a single zero pair. Their
difference is zero, whereas for the displayed example the
difference on either zero pair is odd. On a zero pair the
difference of two entries of $Lz$ is always even.
If $k=\F_q$ there are $2(q-2)$ linear and $2(q-1)$ quadratic
orbits modulo all units. For $q=2$ only the two quadratic orbits
remain. For $q=3$ all six orbits together split into twelve modulo
$U$ if $a=-1$, and remain six if $a=1$.
\end{example}

\paragraph{A lower bound that is not attained.}
Over $\mathbb F_2[T]$ with centers $0,1,T$ and $a=1$, the minimum
degree of a vertex is one and both minimizing vertices have a
two-element zero class. In fact no norm has degree one. Modulo
either monic linear polynomial $p$ the defining cubic has no
root in $\mathbb F_2$, so the quotient by $p$ is a field.
If $p$ divides the norm then multiplication is singular there,
so the element is zero modulo $p$ and $p^3$ divides the norm.
On the other hand $1+\beta-T$ has norm $T^2+T+1$.
Its degree is not divisible by three, so this element is outside
the scalar multiples of units and the first degree there is two.

Degree zero also need not imply invertibility. Over $\Z[T]$
with centers $0,T$ and $a=1$, the element $2$ has norm $4$,
and $2+2\beta$ is a valid equality representative with both
coefficients nonunits.

\paragraph{The sign assumption matters.}
Take $A=\mathbb C[t,t^{-1}]$ with the degree at infinity and
$f=Z(Z-t)+1$. The unique edge has positive weight but
$\delta(t^{-1})<0$. The order is
\[
 \mathbb C[\beta,\beta^{-1},(\beta^2+1)^{-1}],
 \qquad t=(\beta^2+1)/\beta.
\]
Indeed both natural factors are units and these substitutions
give inverse maps. The unit $\beta-\mathrm i$ has different orders
at $\beta=\mathrm i$ and $-\mathrm i$ in the rational function field,
whereas every $c t^n\beta^m$ for $c\in\mathbb C^\times$ has equal
orders there. Thus a connected graph by itself does not suffice.

\paragraph{A nondiscrete, nonnormal example.}
In the group algebra $k[\mathbb Q]$, write $t^q$ for the monomial
of exponent $q$. Use the highest exponent as degree and take
$A=k[t^q:q\in\mathbb Q,\ q\ge1]$ for a field $k$.
The highest term is multiplicative, and the exponent extends to
fractions by subtraction. The element $t^{1/2}=t^{3/2}/t$
is integral over $A$ but is absent from it. The valuation group
is $\mathbb Q$. With centers $0,t,t^{3/2}$ the three weights
are $1,3/2,3/2$, hence the first possible degree is $5/2$.
It is attained by $1+\beta$, for any nonzero constant shift.

\section{Boundaries and arrangements}
\begin{corollary}
Let $X$ be a normal integral projective variety over a field $k$
with global functions $k$, and $D$ a prime divisor. Set
$A=\Gamma(X\setminus D,\mathcal O_X)$. Theorems~\ref{unit},
\ref{norm} and \ref{sharp} apply for the pole degree at $D$
with distinct centers in $A$, at least one nonconstant difference
and $a\in k^\times$. Here $A^\times=k^\times$ and $A_0=k$.
\end{corollary}
\begin{proof}
A function regular off $D$
with nonnegative order at $D$ has no divisorial pole, hence is
global by normality. Thus each nonconstant element has positive
pole order. Restrict the valuation to the fraction field of $A$.
\end{proof}
In particular one may remove a single closed point of any degree
on a smooth geometrically integral projective curve. No common
parameter for the centers is required.

\begin{corollary}
For any domain $B$, distinct centers in $B[T_1,\ldots,T_n]$,
at least one nonconstant difference in the variables, and
$a\in B^\times$, the units of the resulting order modulo
$B^\times$ are freely generated by any $d-1$ natural factors.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{unit} with total degree extended to fractions by
subtraction. Highest homogeneous parts multiply without vanishing.
The units of the polynomial ring are exactly those of $B$.
\end{proof}

\begin{corollary}
Over any field $k$, take nonconstant affine linear forms $f_i$
in $n\ge2$ variables with distinct zero hyperplanes, not all parallel.
Here the hyperplanes are understood geometrically.
Then $\prod_i f_i+a$ for $a\in k^\times$ is absolutely irreducible.
Modulo $k^\times$ any $d-1$ forms freely generate the units of
its coordinate ring.
\end{corollary}
\begin{proof}
Over the algebraic closure choose a direction outside the finitely
many kernels of the linear parts. With coordinate $Z$ along it
write $f_i=c_i(Z-x_i)$ with nonzero constant $c_i$. Distinctness
gives distinct affine centers. Nonparallelism gives a nonconstant
difference. Divide by $\prod c_i$ and apply the polynomial case.
Irreducibility over the fraction field implies irreducibility in
the polynomial ring since the polynomial in $Z$ is monic.
For a unit defined over $k$ remove its powers of the original forms.
A vector in the original coordinate ring becoming scalar after
field extension was already scalar, by extending a basis containing
one. This also covers finite fields.
\end{proof}

More generally assume geometrically distinct hyperplanes, not all
parallel, defined over a finite Galois extension of $k$ and permuted
by its Galois group. Assume their defining product is over $k$.
Normalize each form by making its first nonzero linear coefficient
one, using a fixed ordering of variables. The resulting forms are
permuted exactly and the discarded total scalar lies in $k^\times$
by invariance. Absorb it into the shift. The descended basis modulo
$k^\times$ uses all but one of the products over the orbits.
Indeed an invariant exponent class modulo $\Z\mathbf1$ has an
invariant lift since each permuted vector differs by a constant vector
whose sum is zero in $\Z$. Orbit indicators freely generate the
invariant vectors, and their sum is $\mathbf1$. The scalar descends
as above.

Ford \cite[Example 1.5]{Ford} asks about generation in a setting
of normal varieties over an algebraically closed field, with
irreducibility assumed and the hyperplanes pairwise intersecting.
For distinct hyperplanes the corollary answers that generation
question and also permits partial parallelism and singular
coordinate rings. In characteristic zero the assertion for
individual inputs also follows from \cite{Chen}. For any
fixed input, unit and inverse, embed the finitely generated field of
coefficients into $\mathbb C$. Substituting $T_j=c_j t$ with the
$c_j$ algebraically independent over that field embeds its polynomial
ring and preserves total degrees. After a constant scaling to normalize
the shift, the univariate theorem applies. Removing the resulting
powers of the natural factors, injectivity in the power basis gives
scalar descent. Thus the general domain and valuation hypotheses
are central to the present formulation. Ford's homogeneous
result \cite[Theorem 3.14 and Example 3.15]{Ford} concerns
irreducible homogeneous factors defining distinct hypersurfaces,
with coprime degrees collectively and the invertibility assumption
of his Section 3. For stabilizers in positive characteristic see
\cite[Section 2.3, Proposition 2.19]{SA}. That result treats shift
$-1$ over $\mathbb F_q[x]$, with center differences bounded below
in absolute value by a fixed positive multiple of the maximum
center size, outside finitely many inputs in that family.

Repetitions matter, since $Z^2T+1=0$
gives the Laurent ring $k[Z,Z^{-1}]$ of unit rank one modulo scalars. This refutes the expected rank
with repetitions, while $Z$ still generates modulo constants.
For all parallel forms the equation reduces to a univariate one
after a coordinate change.

\paragraph{An affine example where normalization adds units.}
On $xy(x+y-3)+1=0$ over $\C$, the point $(1,1)$ is singular.
In the function field put $t=(1-1/y)/(x-1)$. Direct substitution
using the equation gives
\[
 x=(t+1)^2/t,\qquad y=-1/(t(t+1)),\qquad x+y-3=t^2/(t+1).
\]
The relation $t^2+(2-x)t+1=0$ gives integrality and makes
$t$ a unit after adjoining it. Since $(t+1)^{-1}=-ty$, the
resulting ring is $\C[t,t^{-1},(t+1)^{-1}]$, an integrally closed
localization with the same fraction field. The two roots of
$t^2+t+1$ both map to $(1,1)$, so $t$ cannot come from the
original ring. In the basis $t,t+1$ modulo constants the vectors
of $x,y$ are $(-1,2),(-1,-1)$. The corollary thus gives index
three for the original units inside the normalized units.
In fact $t^3=1/(xy^2)$, so the class of the new unit $t$ generates
this quotient.

\medskip
\noindent The references to Ford and Soffer Aranov use the preprint
numbering. The reference to Ziegler's 2010 paper uses the author's
manuscript numbering.
\paragraph{Use of AI tools.}
The manuscript was primarily generated and prepared with AI assistance. Independent human verification of the mathematical arguments is not claimed.

\end{document}